\documentclass[11pt,a4paper]{article}
\usepackage[hmargin=27mm,vmargin=25mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{color}
\definecolor{ink}{rgb}{0.05,0.22,0.43}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink,bookmarksnumbered=true]{hyperref}
\hypersetup{pdftitle={Leaf closures and invariant curves in a family of quadratic foliations with a saddle},
 pdfauthor={Nuutti Kuosa},pdfsubject={Complex foliations on the projective plane},
 pdfkeywords={quadratic foliation, leaf closure, minimal set, invariant algebraic curve, saddle}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}

\newcommand{\C}{\mathbb C}
\newcommand{\PP}{\mathbb P}
\newcommand{\R}{\mathbb R}
\newcommand{\F}{\mathcal F}
\newcommand{\Sing}{\operatorname{Sing}}
\newcommand{\LC}{\mathrm{LC}}
\title{Leaf closures and invariant curves in a family of\\quadratic foliations with a saddle}
\author{Nuutti Kuosa}
\date{}
\makeatletter
\renewcommand{\@maketitle}{%
  \begin{center}
    {\LARGE \@title\par}
    \vspace{.8em}
    {\large \@author\par}
  \end{center}}
\makeatother
\begin{document}
\maketitle
\begin{abstract}
For every real $j$ the homogeneous quadratic vector field
$(xz+y^2,-yz+x^2,jxy)$ induces a foliation of the complex projective
plane in which the closure of every regular leaf contains a singularity.
This persists under all sufficiently small complex perturbations at
each parameter. An invariant algebraic curve exists exactly for
$j=0,\pm 2/3$. Near each foliation at $j=\pm 2/3$, the foliations
admitting an invariant algebraic curve form a smooth complex
submanifold of codimension two. The unique irreducible invariant
curve there is a smooth conic varying holomorphically. In an explicit
three-parameter slice at $j=2/3$ this locus is locally a parabola.
For $j\ne0$ a local degree bound yields persistence of the absence
of invariant curves wherever it holds in the real family. For the leaf closures we use the pencil through the common
saddle, comparing solutions along a ray for $0<|j|\le2$ and using
reflection along a circle of directions for $|j|\ge2$.
\end{abstract}

\section{Introduction}

A question recorded by Langevin \cite[B.2.1--B.2.2]{Lang} asks whether
a holomorphic foliation on $\PP^2=\PP^2(\C)$ can have a regular leaf
whose closure avoids all singularities. Write $(\LC)$ for the property
\[
  \overline L\cap\Sing(\F)\ne\varnothing
       \quad\text{for every regular leaf }L\text{ of }\F.
\]
Leaves are full complex leaves and closures are taken in the ordinary
topology. A closed set is saturated at regular points if it contains
the entire leaf through each of its regular points. The closure of a
leaf has this property by the flow-box theorem. Thus $(\LC)$ is equivalent
to the absence of a nonempty compact saturated set in the regular locus.
By compactness any such set contains a minimal one, called an
exceptional minimal set.

We study the foliations $\F_j$ defined by
\begin{equation}\label{eq:field}
 Q_j(x,y,z)=(xz+y^2,-yz+x^2,jxy),\qquad j\in\R .
\end{equation}
All have a saddle $q_0=[0:0:1]$ with eigenvalue ratio $-1$.
There are six other singularities. All seven are simple.
We allow perturbations in the full space of degree-two foliations
with isolated singularities. The coefficient topology is the projective
topology on quadratic triples modulo the vector space of radial terms.
In particular, the coefficients may become nonreal and the symmetries
of \eqref{eq:field} may disappear.

\begin{theorem}\label{th:main}
For every real $j$ the following statements hold.
\begin{enumerate}
\item[\textup{(i)}] The foliation $\F_j$ satisfies $(\LC)$.
\item[\textup{(ii)}] An invariant complex algebraic curve exists if and
only if $j\in\{0,2/3,-2/3\}$. At $j=2/3$ and $j=-2/3$ the unique
irreducible invariant curve is, respectively,
\[
              yz-x^2/3=0\qquad\text{and}\qquad xz+y^2/3=0 .
\]
At every other nonzero real parameter a neighborhood of $\F_j$
is free of invariant algebraic curves.
\item[\textup{(iii)}] There is a neighborhood of $\F_j$ in which every
regular leaf of every foliation accumulates at the continuation of
at least one of the following singularities of $\F_j$.
For $j\ne0$ take the six singularities other than $q_0$.
For $j=0$ it suffices to take the three on $z=0$.
\end{enumerate}
\end{theorem}

The target may depend on the leaf. The neighborhoods in (ii) and
(iii) may be intersected, and no uniform size over the unbounded
parameter line is asserted. For example, a whole complex neighborhood
of $\F_1$ has both $(\LC)$ and no invariant algebraic curve.
For each $j\ne0$, Proposition~\ref{prop:curve-openness} bounds the total
degree of any reduced invariant curve of a nearby foliation by
$\lfloor4+(1+\sqrt{1+4j^2})/(2|j|)\rfloor$. At $j=\pm2/3$
the bound is six. Corollary~\ref{cor:conic} shows that after shrinking
the neighborhoods, every nonempty reduced invariant algebraic curve
is a smooth conic. Proposition~\ref{prop:conic-locus} identifies the
foliations admitting such a curve as a smooth submanifold of complex
codimension two and gives two explicit normal directions at $\F_{2/3}$.
Adding a tangent direction gives a slice in which the locus is a
parabola near the base point (Corollary~\ref{cor:tangent}).

\subsection{Context}
Camacho, Lins Neto and Sad \cite[Proposition~3]{CLS} established an
openness result in the presence of hyperbolic singularities.
In the complex convention hyperbolicity requires a nonreal eigenvalue
ratio, an assumption that fails at $q_0$ for every parameter here.
This also prevents a direct use of the condition $\mathrm{PS}(H)$
in \cite{Geh}. The parity hypothesis of \cite[Theorem~2]{K} requires even
local intersection multiplicity of the two generator components at all
but one real singularity. Here three real singularities are simple.

Camacho and de Figueiredo \cite{CF} used symmetry, sectors and interval
arithmetic to treat the Jouanolou foliations of degrees two through
five. Corr\^ea and Reis \cite{CRe} give results in every degree for
those foliations and a general criterion using curves with Stein
complements and access to attracting domains. In
\cite[Theorem~13]{CRe} the test curves avoid the singular set and
entry is certified on a finite cover. Here the lines of the pencil
all contain the saddle. The maximum principle for a Stein complement
\cite[Lemma~5]{CRe} gives intersection with a line, but access
to a singularity still requires a dynamical argument. We control lifts along a leaf as the line varies. For small nonzero parameters
a symmetry selects an initial sector. A scalar comparison leads
either to a direct contradiction or to a contracting region. For large parameters a different
choice of path forces incompatible bounds on a long-time average.
The two proofs overlap at $|j|=2$. This dividing value is convenient
for the estimates, with no claim of optimality.

For general results on the absence of algebraic solutions see
Jouanolou \cite{Jou}, Lins Neto \cite{LN88} and Lins Neto and
Soares \cite{LS}. Genericity alone cannot decide which members of
a given family admit invariant curves. Even in degree two, the
degrees of invariant curves can be unbounded in a family with fixed
analytic types of singularities \cite[Main Theorem]{LN02}.
Chavarriga, Giacomini and Grau already use four singularities to
solve for a linear cofactor and the degree in a quadratic system
\cite[proof of Theorem~23, pp.~121--122]{CGG}. We use the
order-three symmetry and cofactor restrictions to determine the
parameters admitting invariant curves. For the degree bound we
choose four points at which both the finite local restrictions
and the invertibility of the linear system persist under all
sufficiently small complex perturbations, even when the symmetry disappears.
Finally we give a direct proof of persistence using
both separatrices of the saddle. The argument is self-contained with
respect to the more general persistence results in \cite{Persistence}.

\section{The pencil and the singularities}\label{sec:pencil}
At $[P]$ the homogeneous field gives the direction of $Q_j(P)$
modulo $\C P$. Addition of a radial term $\ell(P)P$ for a linear
form $\ell$, and multiplication by a nonzero constant, preserve the
foliation. The involution $(x,y,z)\mapsto(y,x,-z)$ conjugates $Q_j$
to $Q_{-j}$. Hence we may take $j\ge0$. With $\omega=e^{2\pi i/3}$
we have $Q_j\circ S=S\circ Q_j$ for
\[
 S(x,y,z)=(\omega x,\omega^2 y,z).
\]
In the chart $x=1$ write $t=y/x$ and $w=z/x$. A generator is
\begin{equation}\label{eq:affine}
  \dot t=1-t^3-2tw,\qquad \dot w=jt-w^2-t^2w.
\end{equation}
The only singularity on $x=0$ is $q_0$, since the first component
of $Q_j$ there is $y^2$. In the chart $z=1$ the linear part at $q_0$
is $\operatorname{diag}(1,-1)$. The remaining zeros satisfy
\begin{equation}\label{eq:sing}
  w=\frac{1-t^3}{2t},\qquad s=t^3,\qquad s^2+4js-1=0.
\end{equation}
The two real roots $s_+>0>s_-$ yield six distinct points, two of
them real. At $P=(1,t,w)$ we have $Q_j(P)=rP$ with
$r=w+t^2=(1+s)/(2t)$. The Jacobian $A$ of \eqref{eq:affine} has
\begin{equation}\label{eq:spectrum}
 \operatorname{tr}A=-4r,\qquad \det A=\frac{3(1+s^2)}{2t^2}.
\end{equation}
For $j\ne0$ the matrix $tA$ has positive real determinant and
nonzero real trace. Its eigenvalues are real of the same sign or
form a conjugate pair with nonzero real part. Hence at each of these
six zeros the segment joining the eigenvalues of $A$ misses zero.

Suppose $(\LC)$ fails and let $M$ be a nonempty compact saturated
set avoiding the singularities. It meets every projective line
(cf.\ \cite{CLS} and \cite[Lemma~5]{CRe}).
Otherwise in the affine complement the squared Euclidean norm
attains its maximum on $M$ at an interior point of a regular plaque,
contradicting strict subharmonicity there. When $j=0$, the line $z=0$
is invariant and its complement of the three singularities $t^3=1$
is connected. Meeting this line forces $M$ to contain that punctured
line and hence its singularities. We may therefore assume $j>0$.

\section{A comparison along the positive ray}\label{sec:sector}

\begin{lemma}\label{lem:real}
For $j>0$ the vector field
\[
 P\longmapsto Q_j(P)-\langle P,Q_j(P)\rangle P
\]
on the real unit sphere has no nonconstant periodic orbit.
Consequently $M\cap\PP^2(\R)=\varnothing$.
\end{lemma}

\begin{proof}
A periodic orbit would avoid the poles above $q_0$. At every zero of
$x$ on the orbit we would have $\dot x=y^2>0$, so periodicity forces
$x$ to have constant nonzero sign. The same holds for $y$, and then
for $z$, since $\dot z=jxy$ at every zero of $z$. Projection to
$z=1$ would give a closed orbit in an open quadrant of the field
\[
             (x+y^2-jx^2y,\,-y+x^2-jxy^2).
\]
Indeed the projection on each open hemisphere is a diffeomorphism
and the change of speed has constant sign. The divergence $-4jxy$
has strict constant sign throughout the quadrant. This is the Bendixson criterion, by Green's theorem.

If $M$ contained a real point, the spherical trajectory through a lift
of that point would remain in the compact inverse image of
$M\cap\PP^2(\R)$, by saturation. This set contains no equilibria.
Stereographic projection from a pole and the Poincar\'e--Bendixson
theorem \cite[\S3.7]{Perko} would give a periodic orbit.
\end{proof}

We prove Theorem~\ref{th:main}(i) for $0<j\le2$. The lemma allows us
to follow a leaf over the positive real ray of the pencil through $q_0$.
By symmetry we can choose a sector for its value at one end. The
resulting scalar inequality gives a direct contradiction for
$0<j\le2/3$. For $2/3\le j\le2$ we use it to force entry into a
contracting neighborhood.

\subsection{The lift and its endpoint}

We may replace $M$ by the union of its images under the finite group
generated by $S$ and complex conjugation. The union is again
compact, saturated and disjoint from the singularities, hence
Lemma~\ref{lem:real} applies to the union itself. On $x=0$ we have the
coordinate $\zeta=z/y$, since $q_0$ is excluded, and $S$ acts by
multiplication by $\omega$. As $M$ meets this line, we can choose
\[
          [0:1:\zeta]\in M,\qquad 2\pi/3<\arg\zeta<\pi .
\]
Either boundary ray could be rotated into the real axis.

In the chart $y=1$ the velocity of $x/y$ at the chosen point is $1$.
Thus the leaf lifts $t>0$ near infinity with $w/t\to\zeta$ in the
coordinates of \eqref{eq:affine}. The lift continues over the entire
ray with $\operatorname{Im}w>0$. At real $t>0$ the value $w$ cannot
be real by Lemma~\ref{lem:real}, so $\dot t$ never vanishes there.
The projection to $t$ is continuous on $M$ as a map to $\PP^1$,
since the base point $q_0$ is absent. The inverse image of a compact
subinterval of the ray is thus compact in the chart. There
$|\dot t|$ is bounded away from zero, so $dw/dt$ is bounded as well.

Set
\[
 T=t^{3/2},\qquad v=T-T^{-1},\qquad D=\sqrt{v^2+4}=T+T^{-1},
 \qquad u=w/\sqrt t+v/2=X+iY .
\]
Here $v$ runs over $\R$ and $Y>0$. Using $\dot t=-2Tu$ and
$dv/dt=3D/(2t)$ in \eqref{eq:affine} gives
$du/dt=D/t-(j+Dv/4)/(2tu)$. Thus
\begin{equation}\label{eq:sector-ode}
 u'=\frac23-\frac{H(v)}{12u},\qquad H(v)=v+\frac{4j}{D},\qquad
 u=\frac v2+(\zeta+o(1))v^{1/3}\quad(v\to+\infty),
\end{equation}
where the prime denotes $d/dv$. The unique real zero of $H$ is
$-\ell$, with $\ell>0$ and $\ell\sqrt{\ell^2+4}=4j$.

\subsection{A scalar comparison}

For $X>0$ we seek a quantity whose leading correction to $v$ at
infinity detects the sign of
$\operatorname{Re}\zeta+\operatorname{Im}\zeta/\sqrt3$.
For $v>0$ the functions $v/2$ and $v/6$ solve the equation obtained
by setting $j=0$ in \eqref{eq:sector-ode}. For this auxiliary equation,
$(u-v/2)^3/(u-v/6)$ is constant wherever defined. Indeed,
the derivatives of $u-v/2$ and $u-v/6$ are respectively
$(u-v/2)/(6u)$ and $(u-v/6)/(2u)$. Replacing $v$ in
this quotient by a real variable $L$ and setting its imaginary part
equal to zero gives
\[
             F=X(X-L/2)^2+(X-2L/3)Y^2=0.
\]
We take the larger root
\[
 L=2X+\frac{4Y^2}{3X}+\frac{2Y}{3X}\sqrt{3X^2+4Y^2}>2X .
\]
On this branch
\[
 Y^2=\frac{X(X-L/2)^2}{2L/3-X},\qquad
 F_L=\frac{X(L/2-X)(L-X)}{3(2L/3-X)}>0.
\]
Substituting $X'=2/3-HX/(12|u|^2)$ and $Y'=HY/(12|u|^2)$ in
$F_L L'=-F_X X'-F_Y Y'$ gives
\[
  L'=-\frac{2F_X}{3F_L}+
       \frac{H(XF_X-YF_Y)}{12|u|^2 F_L}.
\]
On $F=0$ we have $XF_X-YF_Y=2[(L-X)Y^2+X^2(X-L/2)]$.
The partial derivatives are
$F_X=(X-L/2)^2+2X(X-L/2)+Y^2$ and $F_Y=2(X-2L/3)Y$.
Put $X=rL$. Eliminating $Y^2$ gives
\[
 \frac{|u|^2}{L^2}=\frac{r(3-4r)}{12(2/3-r)},\qquad
 \frac{F_X}{L^2}=\frac{(1/2-r)(2r^2-2r+1/3)}{2/3-r}.
\]
Thus
\[
 b=-\frac{L(XF_X-YF_Y)}{12|u|^2 F_L}
   =\frac{(3r-1)(2-3r)}{3r(1-r)},\qquad
 -\frac{2F_X}{3F_L}=1+b .
\]
Consequently
\begin{equation}\label{eq:sector-root}
 L'=1-b(r)\frac{H-L}{L},\qquad r=\frac XL\in(0,1/2),\qquad
 b(r)=3-\frac{2}{3r(1-r)}<\frac13 .
\end{equation}

As $Y/X\to0$, we have $L=2X+2Y/\sqrt3+O(Y^2/X)$.
By \eqref{eq:sector-ode} and the choice of $\zeta$,
\[
 L=v+2\left(\operatorname{Re}\zeta+
           \frac{\operatorname{Im}\zeta}{\sqrt3}+o(1)\right)v^{1/3}
   <H(v)
\]
for large $v$. Let $(a,\infty)$ be the component containing these
values of the set where $v>-\ell$, $X>0$ and $H>L$. We have
$X(a)>0$, since $X\to0^+$ would force $L\to\infty$ as $Y(a)>0$.
Hence $H(a)\ge L(a)>0$, so $a>-\ell$ and $H(a)=L(a)$.
In fact $a<0$. Otherwise an integrating factor in
\[
 (H-L)'=-4jv/D^3+b(r)(H-L)/L
\]
would give $H-L<0$ immediately to the right of $a$.

It follows from \eqref{eq:sector-root} that
\begin{equation}\label{eq:sector-cmp}
                  L'>\frac43-\frac{H}{3L}\qquad(v>a).
\end{equation}
If $U>0$ on $[v_1,\infty)$, $v_1\ge a$, satisfies
$U'\le4/3-H/(3U)$ and $H-U\to0$, then $L(v_1)<U(v_1)$.
Indeed $(L-U)'>H(L-U)/(3LU)$ for $v>v_1$. Multiplication by
$\exp(-\int_{v_1}^v H/(3LU))$ gives a strictly increasing weighted
difference, including when $v_1=a$ and the initial difference is zero.
Thus a nonnegative difference at $v_1$ would become strictly positive
and increasing, while bounded above by $H-U$.

For $0<j\le2/3$ write $j=(1-\alpha^2)/(4\alpha)$, so
$1/3\le\alpha<1$ and $T^2=\alpha$ at $v=-\ell$. For $v>-\ell$
take $U=T-\alpha/T>0$. Then
\[
 H-U=\frac{(1-\alpha)(T^2-\alpha)}{\alpha T(T^2+1)}>0,\qquad
 U'=1-\alpha\frac{H-U}{U}\le\frac43-\frac{H}{3U}.
\]
As $H-U\to0$, comparison at $a$ contradicts $U(a)<H(a)=L(a)$.

\subsection{Distance to the singularity}

Suppose $2/3\le j\le2$. For $v\ge0$ take $V=v+j/T$. The identities
\[
 H-V=\frac{j(3T^2-1)}{T(T^2+1)},\qquad
 \frac43-\frac{H}{3V}-V'=\frac{j(3j-2)}{3(T^2+1)(T^2+j-1)}
\]
give $L(0)<V(0)=j$. We estimate the distance from $a$ to $-\ell$
by measuring the decrease of $L/(v+\ell)$ in logarithmic time.

Write $d=\sqrt{\ell^2+4}$, so $4j=\ell d$ and
$2/\sqrt3\le\ell<5/2$. On $[-\ell,0]$ the quotient
\[
 h(v)=\frac{H(v)}{v+\ell}=1+\frac{\ell(\ell-v)}{D(d+D)}
\]
extends across $-\ell$ and satisfies
\[
 \min\{d/2,1+\ell^2/d^2\}\le h(v)
 \le 1+\frac{4}{3\sqrt3}<1.77 .
\]
For the lower bound it suffices to check the endpoints, as
$\ell(\ell-v)$ is affine and $D(d+D)$ is convex.
Indeed, for $c\ge0$ a lower bound $\ell(\ell-v)\ge cD(d+D)$
at both endpoints holds throughout the interval by concavity
of the difference.
The upper bound follows from the mean value theorem applied to $H$,
using $\max_{v\in\R}|v|/D^3=1/(6\sqrt3)$.

Set $s=v+\ell$ and $k(v)=L(v)/s$. By \eqref{eq:sector-cmp},
\[
 \frac{dk}{d\log s}>\frac43-k-\frac{h}{3k}>
                -\frac{(k-2/3)^2+4/25}{k}\qquad(a<v\le0).
\]
We have $k(a)=h(a)$ and $k(0)<d/4$. For $\ell\le2$ these give
$k(a)>1.15$ and $k(0)<0.71$. For $\ell\ge2$ they give
$k(a)>1.40$ and $k(0)<0.81$. The chain rule, valid regardless of
the monotonicity of $k$, gives
\begin{equation}\label{eq:sector-time}
 \log\frac{\ell}{a+\ell}>
 \int_{k(0)}^{k(a)}\frac{k\,dk}{(k-2/3)^2+4/25}>\log 5 .
\end{equation}
For the last estimate, put $b=2/5$ and $p=k-2/3$. A primitive is
$\tfrac12\log(p^2+b^2)+\tfrac53\arctan(p/b)$.
On $[0.71,1.15]$ the ratio of the final and initial arguments of
the logarithm exceeds $12/5$, and the tangent of the angle difference
exceeds $24/25$. On $[0.81,1.40]$ the corresponding bounds are
$7/2$ and $7/8$. Using $\log x\ge2(x-1)/(x+1)$ for $x\ge1$ and
$\arctan t\ge\pi/4-(1-t)/(1+t)$ for $0<t\le1$, with $\pi>3.14$,
gives a lower bound exceeding $1.62$ in both cases.
Since $\sum_{m=0}^6 1.62^m/m!>5$, this proves \eqref{eq:sector-time}.
In particular $0<a+\ell<\ell/5<1/2$.

\subsection{A contracting neighborhood}

We now use complex coordinates $Z=v+\ell$ and $B=u-Z/3$ near the
singularity $v=-\ell$, $u=0$. On $|Z|\le1$ the square root
$D=\sqrt{v^2+4}$ has a holomorphic branch with positive real part.
Also $T=(v+D)/2$ has positive real part, since a purely imaginary
$T$ would give $|\operatorname{Im}v|\ge2$ from $v=T-T^{-1}$.
The inverse formulas $t=T^{2/3}$ and $w=\sqrt t(u-v/2)$ use the
branches positive for positive $T$. Since $T'=T/D$ the map is
locally invertible. It is also injective on the box, since
$|\arg T|<\pi/2$ and $t$ thus determines $T$, then $v$ and $u$
follow from $T$ and $w$.

Choosing $\dot v=-u$ in \eqref{eq:sector-ode} gives the generator
\begin{equation}\label{eq:sector-box}
        \dot Z=-Z/3-B,\qquad
        \dot B=-B/3+\frac{h(v)-4/3}{12}Z .
\end{equation}
Indeed, the original $v$-component is $-3D\sqrt t\,u$.
The factor $3D\sqrt t$ is a holomorphic unit, so the relation
between the generators extends across $u=0$.

To bound $p=h-1=\ell(\ell-v)/(D(d+D))$, write $\rho=|v|$.
Since $|\operatorname{Im}v|\le1$,
\[
 \operatorname{Re}(D^2)\ge\rho^2+2,\qquad
 \operatorname{Re}D\ge\sqrt{\rho^2+2}\ge d/2 .
\]
The last step uses $\rho\ge\ell-1$ and
$(\ell-1)^2+2-d^2/4=3\ell^2/4-2\ell+2>0$.
Cauchy--Schwarz gives $(\ell+\rho)/\sqrt{\rho^2+2}
\le\sqrt{1+\ell^2/2}\le d/\sqrt2$,
hence $|p|\le2\ell/(3\sqrt2)<5/(3\sqrt2)$.
Moreover $\operatorname{Re}p\ge0$. For $\operatorname{Im}v\ge0$,
we have $\operatorname{Re}v<0$, so $D$ and $d+D$ have arguments in
$[-\pi/4,0]$. The arguments of both $\ell-v$ and $D(d+D)$ lie in
$[-\pi/2,0]$. Conjugation gives the other case. Thus
$|h-4/3|=|p-1/3|\le\sqrt{3/2}$.

For $N=\max(|Z|,16|B|/5)$, the upper right Dini derivative along
the real forward flow of \eqref{eq:sector-box} satisfies, on $N\le1$,
\[
 D^+N\le\left(-\frac13+
       \max\left\{\frac5{16},\frac{16}{5}\frac{\sqrt{3/2}}{12}\right\}
       \right)N .
\]
Indeed $D^+|Z|\le-|Z|/3+|B|$ and
$D^+|B|\le-|B|/3+\sqrt{3/2}\,|Z|/12$. Apply these bounds to
each active term, using $|B|\le5N/16$ and $|Z|\le N$.
The coefficient is negative since $2\sqrt6/15<1/3$ and $5/16<1/3$.
Integrating the inequality for the locally Lipschitz function $N$
shows that trajectories starting in the box
remain there and converge exponentially to the origin.

At $v=a$ we have $Z=s=a+\ell$, $L<1.77s$ and
$Y^2\le X(L/2-X)$ by the defining equation of $L$. Consequently
\[
 |B|^2\le s^2/9+X(L/2-2s/3)
     \le\max\{s^2/9,(L/2-s/3)^2\}.
\]
Hence $|B|<0.56s$ and $N<1$ by \eqref{eq:sector-time}.
The forward trajectory through this lift lies in its leaf.
By closedness and saturation $M$ contains the singularity at the
origin of the box, a contradiction. This proves $(\LC)$ for
$0<j\le2$.

\section{Reflection along a circle}\label{sec:circle}

We now assume $j\ge2$ and return to the compact set $M$ of
Section~\ref{sec:pencil}. In this argument we use neither the choice
of sector nor the exclusion of real points. The circle $|t|=1$ will
force a nonzero average for a coordinate of the lift. To bound that
average we pair the two sides of each half-period, controlling
differences of the coordinate by the variation of its square.

\subsection{Continuation at a tangency}
Use representatives
\[
  x=e^{i\phi/3},\qquad y=e^{-i\phi/3},\qquad z=u,\qquad
  q=u-iS,\quad S=\sin\phi,\quad C=\cos\phi .
\]
All notation for the lift is local to this section. In particular
$S$ now denotes the sine. As $\phi$ runs
over the real axis we traverse the circle of directions repeatedly.
At each angle there is a point of $M$ with such a representative,
and $u$ is uniformly bounded on these representatives since $q_0\notin M$.

Allowing $\phi$ to vary locally in $\C$ gives holomorphic coordinates
$(\phi,u)$. Subtract the radial vector with multiplier
$(x^3+y^3)/2=C$ to preserve $xy=1$. The resulting equations are
$\dot\phi=-3i q$ and $\dot u=j-uC$. With a prime denoting differentiation
along the real $\phi$-axis the lift satisfies
\begin{equation}\label{eq:circle}
 3q'=-4i C+\frac{SC+ij}{q},\qquad
 3(q^2)'=-8iCq+2(SC+ij)
\end{equation}
where $q\ne0$.

\begin{lemma}
Starting at a point of $M$ over $\phi=0$, one can continue the lift
in the same leaf for all $\phi\ge0$. The lift is continuous and
$q^2$ is continuously differentiable, with the second equation of
\eqref{eq:circle} holding everywhere.
\end{lemma}
\begin{proof}
At $q=0$ we have $\dot q=\dot u=j-iSC\ne0$. Thus $q$ is a local
parameter along the leaf and $d\phi/dq$ has a simple zero.
The projection to the $\phi$-coordinate has the local form of a
square in a holomorphic coordinate. One can choose either outgoing
branch over the real interval. At such a junction the equation for
$q^2$ extends by continuity of its right hand side.

Continue the regular solution up to its first zero or endpoint,
choosing a new branch at each zero. Each such zero is isolated.
If this construction stops at a finite angle, either a single
regular arc ends there or the successive junctions increase to that
angle. In both cases the bounded
right hand side gives a limit of $q^2$. The continuous square root
along the lift has a limit too. For a nonzero limiting square its two
roots have disjoint neighborhoods and the tail stays in just one.
In the second case the limiting square must be zero.
A limit of zero gives the one-sided derivative
$2(SC+ij)/3\ne0$ for the square, excluding accumulation of zeros.
The limiting point belongs to $M$. In a flow box there, the final
part of the incoming path has locally constant transverse
coordinate, also at a junction since the local square model lies
in one plaque. The transverse coordinate is thus constant
on a final interval, so the path lies there in the plaque through
the limiting point. We may thus extend
on the same leaf by a regular inverse or by the square model.
Saturation keeps the continuation in $M$.
\end{proof}

\subsection{A bound for reflected values}
Write $q=X+iY$. The imaginary part of the second equation gives
\begin{equation}\label{eq:average}
 3(XY)'=j-4CX,\qquad
 j=4\lim_{N\to\infty}\frac1{2\pi N}\int_0^{2\pi N}CX\,d\phi ,
\end{equation}
since the endpoint term $3((XY)(2\pi N)-(XY)(0))/(2\pi N)$ tends to
zero by boundedness. Away from zeros of $q$ the first
equation gives $3(X^2)'=SC+\operatorname{Re}((SC+ij)e^{-2i\arg q})$.
In particular
\begin{equation}\label{eq:variation}
 SC-\sqrt{j^2+S^2C^2}\le3(X^2)'\le SC+\sqrt{j^2+S^2C^2}.
\end{equation}
The zeros of $q$ are locally finite, so $X^2$ is locally Lipschitz
and the bounds integrate across them.

Fix $J_0=2$ and put $\widetilde X=J_0X/j$. The average identity in \eqref{eq:average}
holds with $j,X$ replaced by $J_0,\widetilde X$. So does \eqref{eq:variation}, since
for each sign and each real $v$ the function
\[
 \frac{\sqrt{j^2+v^2}\pm v}{j^2}
       =\frac{1}{\sqrt{j^2+v^2}\mp v}
\]
decreases with $j>0$. Put
\[
 A(h)=\int_0^h\sqrt{J_0^2+\sin^2 t\cos^2 t}\,dt,\qquad
 B(h)=A(h)-\tfrac12\sin^2 h .
\]
For $0<h\le\pi/2$ we have $A(h)\ge J_0h\ge\sin^2 h$ and $B(h)>0$.

\begin{lemma}\label{lem:pair}
Let $m=\pi/2+k\pi$ with $k$ a nonnegative integer and write
$\widetilde X_\pm=\widetilde X(m\pm h)$, where $0\le h\le\pi/2$. Then
\begin{equation}\label{eq:pair}
 3|\widetilde X_+-\widetilde X_-|^2\le P(B(h)),\qquad
 P(b)=4b+\frac{\max(0,2b-J_0^2)^2}{4b(J_0^2/3-1/4)}
 \quad(b>0),\qquad P(0)=0 .
\end{equation}
\end{lemma}
\begin{proof}
Assume $h>0$. If $\widetilde X_+\widetilde X_-\ge0$, the left side is at most
$3|\widetilde X_+^2-\widetilde X_-^2|$. The term $SC$ at $m+t$ equals $-\sin t\cos t$
and has zero integral over $[-h,h]$. Integration of the scaled
bounds therefore gives $3|\widetilde X_+^2-\widetilde X_-^2|\le2A(h)\le4B(h)$.

If $\widetilde X_+\widetilde X_-<0$, choose $v\in(-h,h)$ with $\widetilde X(m+v)=0$.
Put $s=\sin^2v$ and $b=B(h)$. Integrate the lower bound from
$m-h$ to $m+v$ and the upper bound from $m+v$ to $m+h$.
Since $A$ is odd, this yields
\[
 3\widetilde X_-^2\le b+s/2+A(v),\qquad 3\widetilde X_+^2\le b+s/2-A(v).
\]
The tangent bound for the square root at $b^2$ gives
\begin{align*}
 3|\widetilde X_+-\widetilde X_-|^2
  &\le2b+s+2\sqrt{(b+s/2)^2-A(v)^2}\\
  &\le4b+2s+\frac{s^2/4-A(v)^2}{b}\\
  &\le4b+\frac{(2b-J_0^2)s-(J_0^2/3-1/4)s^2}{b}.
\end{align*}
By oddness $|A(v)|\ge J_0|v|$, so
$A(v)^2\ge J_0^2v^2\ge J_0^2(s+s^2/3)$ by
$\arcsin r\ge r+r^3/6$ on $[0,1]$, obtained by integrating
$(1-r^2)^{-1/2}\ge1+r^2/2$. Maximizing the last quadratic
over $s\ge0$ proves \eqref{eq:pair}.
\end{proof}

\subsection{Contradiction to the average}
On each interval $[k\pi,(k+1)\pi]$, the two cosine values at
$m\pm h$ have opposite signs for $h>0$ and magnitude $\sin h$.
Pairing these values gives
\[
  \int_{k\pi}^{(k+1)\pi} C\widetilde X\,d\phi
  =\int_0^{\pi/2} C(m+h)(\widetilde X_+-\widetilde X_-)\,dh
  \le\int_0^{\pi/2}\sin h\,|\widetilde X_+-\widetilde X_-|\,dh .
\]
Applying Lemma~\ref{lem:pair} and summing over $2N$ intervals in
\eqref{eq:average} gives
\begin{equation}\label{eq:upper}
 J_0\le\frac4\pi\int_0^{\pi/2}\sin h\sqrt{P(B(h))/3}\,dh .
\end{equation}
As $\sqrt{4+1/4}<33/16$ we have
\[
  B(h)\le33h/16-\tfrac12\sin^2 h\le11/4
\]
by monotonicity of the middle expression and $\pi<22/7$.
For $B>2$ the additional term in $P(B)$ is bounded by
$(3/2)^2/(8(4/3-1/4))<1/3$. For $B\le2$ it vanishes. Hence
\[
 \int_0^{\pi/2}P(B(h))\sin h\,dh
 \le 4(33/16-1/3)+1/3=29/4 ,
\]
using $\int_0^{\pi/2}h\sin h\,dh=1$ and
$\int_0^{\pi/2}\sin^3h\,dh=2/3$. Cauchy--Schwarz for the probability
measure $\sin h\,dh$ on this interval now turns \eqref{eq:upper} into
\[
  2\le \frac4\pi\sqrt{29/12}<2
\]
since $\pi^2>29/3$. This completes the proof of
Theorem~\ref{th:main}\,\textup{(i)}.

\section{Invariant algebraic curves}\label{sec:curves}

An invariant curve gives a linear cofactor regardless of its degree.
For \(j>0\), the saddle and the three points over the negative root of
\eqref{eq:sing} each allow only finitely many values of the local
cofactor, independently of the degree of the reduced curve.
We first use the symmetry to turn these restrictions into arithmetic
conditions on \(j\).  We then use the positions of the same four points
to bound the degree under small complex perturbations without any
symmetry assumption.

\begin{lemma}\label{lem:curve-cofactor}
Let \(Q\) be a homogeneous quadratic vector field and let \(f\) be a
reduced homogeneous polynomial of degree \(n>0\) with \(Q(f)=Kf\).
Suppose \(Q(P)=rP\) for \(P\ne0\).  In a chart \(\ell=1\) given by a
linear form with \(\ell(P)=1\), write \(\lambda,\mu\) for the eigenvalues
at \(P\) of the field \(V(u)=Q(u)-\ell(Q(u))u\).  Then
\[
  \kappa_P:=K(P)-nr=a\lambda+b\mu
  \qquad (a,b\in\mathbb Z_{\ge0}).
\]
If \(\lambda\mu\ne0\) and \(\lambda/\mu\notin\R_{>0}\), then
\(\kappa_P\in\{0,\lambda,\mu,\lambda+\mu\}\).
\end{lemma}

\begin{proof}
For the spectral condition see \cite{Walcher}, \cite[Theorems~13--14]{CGG} and
\cite[Theorem~4.1 and Remark~4.3]{DFM}. For the three exponent
pairs at points on the curve, compare also \cite[Proposition~2.4
of the author's version]{Coutinho}, for nondegenerate foliations
and ratios outside the positive rationals. We give a local proof.
Euler's identity gives \(V(g)=(K-n\ell(Q))g\) for the restriction
\(g=f|_{\ell=1}\).  Its lowest nonzero homogeneous term at \(P\)
is an eigenvector of the linear part of \(V\) acting by derivation,
with eigenvalue \(\kappa_P\).  Triangularizing the linear part gives
the stated sums, including zero for a constant term.

Under the additional hypotheses, choose eigenvector coordinates.
The two eigendirections extend to smooth formal invariant curves.
Indeed, solving the invariance equations for graphs tangent to the
axes requires division at order \(m\ge2\) by \(m\lambda-\mu\) or
\(m\mu-\lambda\), both nonzero.  Straightening the two graphs gives
formal coordinates \(u,v\) with \(V(u)=uA\), \(V(v)=vB\), where
\(A(0)=\lambda\) and \(B(0)=\mu\).

Write \(g=u^a v^b h\), with \(h\) divisible by neither coordinate.
Since the curve is reduced, its singular locus is locally
isolated or empty. The local algebra defined by \(g\) and its
two partial derivatives has finite dimension. Its defining ideal
contains a power of the maximal ideal, a property preserved under
completion and formal coordinate change. A repeated axis would
divide all three generators, which is impossible. Thus both exponents
are at most one.
Now \(V(h)=Ch\) for a formal series \(C\).  If \(h(0)=0\), its
restrictions to the two axes have finite positive orders \(p,q\).
Comparing leading terms on the axes gives \(C(0)=p\lambda=q\mu\),
contrary to the ratio hypothesis.  Thus \(h\) is a unit and \(C(0)=0\),
as required.
\end{proof}

\begin{proposition}\label{prop:curve-parameters}
For real \(j\), the foliation \(\F_j\) has an invariant algebraic curve
if and only if \(j\in\{0,2/3,-2/3\}\). For each of \(j=\pm2/3\),
the conic in Theorem~\ref{th:main}\,\textup{(ii)} is the only
irreducible invariant curve.
\end{proposition}

\begin{proof}
The line \(z=0\) is invariant at \(j=0\), and
\[
 Q_j(yz-x^2/3)=-z(yz-x^2/3)+(j-2/3)xy^2
\]
gives a smooth invariant conic at \(j=2/3\).  The change of sign of
\(j\) carries this conic to \(xz+y^2/3=0\) at \(j=-2/3\).

Suppose \(j>0\). The reduced union of the \(S\)-translates of an
irreducible invariant curve is \(S\)-invariant. More generally, let
\(f\) be a reduced equation for any nonempty invariant curve preserved
by \(S\) as a set. Then \(n=\deg f>0\) and \(f\circ S=\xi f\)
for some scalar \(\xi\).
Tangency at smooth points implies that each irreducible factor of \(f\)
divides \(Q_j(f)\), hence \(Q_j(f)=Kf\) with \(K\) linear.  Equivariance
gives \(K\circ S=K\), so \(K=kz\).  At \(q_0\) the eigenvalues are
\(1,-1\) and the radial multiplier is zero.  Lemma~\ref{lem:curve-cofactor}
therefore gives \(k\in\{0,1,-1\}\).

Write \(s_+>0>s_-\) for the roots in \eqref{eq:sing}.  Since
\(s_+s_-=-1\), we have
\begin{equation}\label{eq:dj}
 d_j:=\frac{1-s_+}{1+s_+}\in(0,1),\qquad
 j=\frac{d_j}{1-d_j^2},\qquad
 \frac{1-s_-}{1+s_-}=-\frac1{d_j}.
\end{equation}
At the real point over \(s_-\), the discriminant in \eqref{eq:spectrum}
is \(-2(s_-^2-4s_-+1)/t^2<0\).  The real number \(kw-nr\) must
therefore be zero or the trace \(-4r\). Since \(w/r=-1/d_j\), this gives
\[
                       -k/d_j\in\{n,n-4\}.
\]

If \(k=0\), then \(n=4\).  At \(q_0\) the lowest term of \(f(x,y,1)\)
lies in the kernel of \(x\partial_x-y\partial_y\), so it is a
multiple of \((xy)^m\) for some \(m\ge0\).  Thus \(\xi=1\), leaving
\[
 f=a z^4+b xyz^2+c x^3z+e y^3z+h x^2y^2.
\]
Comparing coefficients of \(xyz^3,x^3z^2,y^3z^2,x^4y,xy^4\) in
\(Q_j(f)=0\) gives \(4ja=b+3c=b-3e=jc+2h=je+2h=0\).
Since \(j>0\), all coefficients vanish, a contradiction.

If \(k=\pm1\), then \(d_j=1/m\) for an integer \(m\ge2\).
At the real point over \(s_+\), divide the cofactor value and the
eigenvalues by \(r\).  By \eqref{eq:spectrum} and the first assertion
of Lemma~\ref{lem:curve-cofactor},
\[
 \frac{k}{m}-n
 =a\bigl(-2+\sqrt{1-3/m^2}\bigr)
  +b\bigl(-2-\sqrt{1-3/m^2}\bigr),
 \qquad a,b\in\mathbb Z_{\ge0}.
\]
For \(m\ge3\), the inequalities \((m-1)^2<m^2-3<m^2\) make the
square root irrational.  Rationality forces \(a=b\), which would
make \(k/m-n\) an integer. Thus \(m=2\), giving \(j=2/3\).

For uniqueness at \(j=2/3\), put \(g=yz-x^2/3\). Since
\(g\circ S=\omega^2 g\), no translate of a different irreducible
curve can equal this conic. If a second irreducible invariant
curve existed, let \(f\) define the reduced union of its translates.
By the preceding argument its cofactor is \(kz\) with \(k=\pm1\).
The product \(fg\) is still reduced and defines an \(S\)-invariant
union. Its cofactor is \((k-1)z\), but the value \(-2\) is excluded
at \(q_0\) and the value \(0\) by the quartic calculation above.
This proves uniqueness. The involution of Section~\ref{sec:pencil}
gives the assertion at \(j=-2/3\).
\end{proof}

\begin{proposition}[Local degree bound]\label{prop:curve-openness}
For each real \(j\ne0\), set
\[
 d_j=\frac{2|j|}{1+\sqrt{1+4j^2}},\qquad
 N_j=\left\lfloor 4+\frac1{d_j}\right\rfloor .
\]
There is a complex coefficient neighborhood of \(\F_j\) in which
every reduced invariant algebraic curve has total degree at most
\(N_j\). If \(j\ne\pm2/3\), the neighborhood can be chosen to
contain no foliation with an invariant algebraic curve.
\end{proposition}

\begin{proof}
Since \(d_{-j}=d_j\), the involution reduces the proof to \(j>0\),
where \(d_j\) agrees with \eqref{eq:dj}. Put \(E=(0,0,1)\) and \(P_i=S^i(1,t,w)\) for
\(0\le i\le2\), using the real cube root of \(s_-\).  The \(P_i\)
form a basis by the invertibility of the order-three Fourier matrix
and \(tw\ne0\).  They have the same radial multiplier \(r\ne0\) and
\(\sum_i P_i=3wE\).

Choose quadratic representatives \(Q\) continuously near \(\F_j\),
with value \(Q_j\) at the base point.  This amounts to choosing a
linear complement to the radial fields and fixing a projective
normalization locally.  Continue the four simple singularities in
fixed affine charts, keeping the notation
\(E,P_i\) for their normalized lifts. We use \(z=1\) for \(E\)
and \(\omega^{-i}x=1\) for \(P_i\). Write \(r_E,r_i\) for the
corresponding radial multipliers and \(E=\sum_i c_iP_i\).
All these data vary continuously. At \(Q_j\) we have
\(r_E=0\) and \(c_i=1/(3w)\), hence
\(r_E-\sum_i c_i r_i=-r/w=d_j>0\), so this difference stays bounded
away from zero. For any reduced invariant curve of total degree \(n\),
the cofactor \(K\) of its reduced equation is linear. Evaluating it
at \(E=\sum_i c_iP_i\) gives
\begin{equation}\label{eq:fourpoints}
 n=\frac{\sum_i c_i\kappa_{P_i}-\kappa_E}{r_E-\sum_i c_i r_i}.
\end{equation}
At \(Q_j\) the three charts at \(P_i\) are carried into one another
by \(S\), so the linearizations are conjugate. At the real point the
eigenvalues are nonreal conjugates with nonzero real part. Their
ratio is nonreal, and the ratio at \(E\) is \(-1\). The eigenvalues at
each of the four points are distinct and nonzero. Label them
continuously nearby. Their ratios stay off the positive real axis,
so Lemma~\ref{lem:curve-cofactor} gives at most \(4^4\) continuous
choices for the right side of \eqref{eq:fourpoints}.

At \(Q_j\) each candidate value has the form
\[
 -\frac{\kappa_E}{d_j}-\frac13\sum_{i=0}^2\frac{\kappa_{P_i}}r,
 \qquad
 \kappa_E\in\{0,1,-1\},\qquad
 \operatorname{Re}\!\left(\frac{\kappa_{P_i}}r\right)\in\{0,-2,-4\}.
\]
Here \(r\) is real and each trace at \(P_i\) is \(-4r\).
All candidate real parts are at most \(4+1/d_j<N_j+1\).
By continuity and finiteness they remain below \(N_j+1\) near
\(Q_j\), so the integer \(n\) is at most \(N_j\).

Now suppose \(j\ne2/3\). For each fixed degree \(n\), existence
of a homogeneous \(f\ne0\)
with \(f\mid Q(f)\) is closed.  Indeed, the columns \(xf,yf,zf,Q(f)\)
in degree \(n+1\) must have rank at most three, and the first three
are independent.  The resulting closed incidence set projects to a
closed set since \([f]\) ranges over a projective space.  Every
irreducible factor of such an \(f\) is invariant, even with repeated
factors, by the product rule in characteristic zero.
Proposition~\ref{prop:curve-parameters} excludes \(Q_j\) from each of
the finitely many closed sets up to the degree bound. The involution
of Section~\ref{sec:pencil} transports the conclusion to \(j<0\).
This proves
part~\textup{(ii)} of Theorem~\ref{th:main}.
\end{proof}

There is a classical alternative to the degree bound when
$|j|>\sqrt3/2$. Take $j>0$ by symmetry. At the points over $s_+$
the discriminant divided by $r^2$ is $4(1-3d_j^2)$, negative exactly
when $j>\sqrt3/2$. Then all six points other than $q_0$ have nonreal
eigenvalue ratios, and all seven ratios stay off the positive real
axis under small perturbations. The branch argument in
Lemma~\ref{lem:curve-cofactor} gives only smooth points and ordinary
nodes on a reduced invariant curve (at regular points use a flow box).
Thus \cite[Theorem~1]{CLN} gives degree at most four. The four-point
argument above also works for $0<|j|\le\sqrt3/2$.

Ferrer and Vainsencher \cite[Section~3.5]{FV} state that the
projection from the incidence of invariant smooth conics is
generically injective. For a proof see \cite[Lemma~4.2.12]{Ferrer}.
Here we must also exclude a single curve of higher degree approaching
a multiple of the conic. Such limits are excluded from geometric
multiplicity in \cite[Definition~6.1 and the discussion following
it]{CLP} by the degree bound in that definition.
At the conic parameters the local cofactor at the singularity
continuing $q_0$ detects the multiplicity of a limiting conic.

\begin{corollary}[Curves near the conic parameters]\label{cor:conic}
For each $j=\pm2/3$ there is a neighborhood of $\F_j$ in the full
complex coefficient space in which every nonempty reduced invariant
algebraic curve is a smooth conic. In particular, each foliation in
this neighborhood has at most one irreducible invariant algebraic
curve.
\end{corollary}

\begin{proof}
By the involution it suffices to treat $j=2/3$. Write $g=yz-x^2/3$.
If the assertion fails, the local section used in
Proposition~\ref{prop:curve-openness} gives representatives
$Q_\nu\to Q_{2/3}$, each with a nonempty reduced invariant curve
that is not a smooth conic. The same proposition bounds their degrees
by six. Pass to a subsequence of constant degree $n$, normalize the
reduced equations $f_\nu$ to have coefficient norm one and pass to
a further subsequence with $f_\nu\to f\ne0$.

Write $Q_\nu(f_\nu)=K_\nu f_\nu$. For the limit $f$, the coefficient
vectors of $xf,yf,zf$ in degree $n+1$ are independent. Fix a three-row
minor nonzero at $f$, hence also at $f_\nu$ for large $\nu$. Solving
the corresponding three equations gives $K_\nu\to K$ and
$Q_{2/3}(f)=Kf$. By the product rule every irreducible factor of $f$
is invariant. Proposition~\ref{prop:curve-parameters} therefore gives
$f=cg^m$ for some $c\ne0$ and $m\ge1$. Since $Q_{2/3}(g)=-zg$,
we have $K=-mz$.

The simple singularity $q_0$ continues by the implicit function
theorem. Its normalized lift $E_\nu$ in $z=1$ satisfies
$Q_\nu(E_\nu)=r_\nu E_\nu$, with $r_\nu\to0$. The local eigenvalues
$\lambda_\nu,\mu_\nu$ in this chart tend to $1,-1$, respectively,
so their ratio stays off the positive real axis. Applying
Lemma~\ref{lem:curve-cofactor} to the reduced equations $f_\nu$
for large $\nu$ gives
\[
 K_\nu(E_\nu)-nr_\nu\in
 \{0,\lambda_\nu,\mu_\nu,\lambda_\nu+\mu_\nu\}.
\]
As $K_\nu(E_\nu)\to-m$ and $nr_\nu\to0$, we get $-m\in\{0,1,-1\}$.
Thus $m=1$ and $n=2$. Since $f_\nu\to cg$ and nonsingularity of
quadratic forms is open, the curves are smooth conics for all large
$\nu$, a contradiction. Finally, the reduced union of two distinct
irreducible invariant curves would itself be invariant and could
not be a smooth conic.
\end{proof}

The corollary allows the conic to disappear. Indeed, varying the
real parameter slightly away from either conic parameter already
gives foliations without any invariant algebraic curve.

Ferrer and Vainsencher \cite[Theorem~3.6]{FV} give codimension
$2(d-1)$ for the closure of the invariant smooth conic locus in
degree $d\ge2$. We use the differential test in the proof of
\cite[Lemma~4.2.12]{Ferrer}, applied there to a different quadratic
example. Here Corollary~\ref{cor:conic} lets us identify the image
locally with the locus for curves of arbitrary degree.

\newpage
\begin{proposition}[The local curve locus]\label{prop:conic-locus}
For each $j=\pm2/3$ there is a neighborhood $U$ of $\F_j$ in the
full complex coefficient space in which the foliations admitting an
invariant algebraic curve form a closed complex submanifold of $U$
of codimension two. On this submanifold the unique invariant conic
depends holomorphically on the foliation as a point of the projective
space of conics.
\end{proposition}

\begin{proof}
By the involution take $Q=Q_{2/3}$ and $g=yz-x^2/3$.
Let $S_i$ be the space of ternary forms of degree $i$ and
$R=(x,y,z)$. The coefficient space is open in
$\mathbb P(S_2^3/S_1 R)$, of dimension $18-3-1=14$.
Choose local holomorphic representatives $P$ of foliations and
$f$ of conics in $\mathbb P(S_2)$. The incidence equation is
$P(f)=0$ in $S_3/fS_1$. These quotients form a holomorphic bundle
of rank seven since multiplication by $f$ is injective.
At the pair represented by $(Q,g)$ the derivative in the field
direction is $\Delta\mapsto\Delta(g)\bmod gS_1$. It is onto since
the partial derivatives of $g$ span $S_1$. It kills radial triples
and the scaling direction $Q$ by Euler's identity and $Q(g)=-zg$.
Thus the incidence is smooth of dimension $14+5-7=12$ near this pair.

A tangent vector in the kernel of projection to foliations is
represented by $h\in S_2$ modulo $\C g$. Differentiating $P(f)=Kf$
at $(Q,g)$ with zero field variation gives $Q(h)+zh=Lg$ for some $L\in S_1$. Indeed the cofactor
is holomorphic on the incidence by the minor argument in
Corollary~\ref{cor:conic}. Put $H(x)=h(x,x^2/3,1)$. In the chart
$z=1$ the velocity along the conic is $\dot x=x-x^4/9$ and the
third component of $Q$ there is $2x^3/9$. Euler's identity gives
\[
 (x-x^4/9)H'(x)+(1+4x^3/9)H(x)=0.
\]
A lowest nonzero term $a x^k$ would give $(k+1)a=0$.
Hence $H=0$. Since the affine part is dense in the irreducible
conic, $h$ is a multiple of $g$. The projection $\pi$ is therefore
an immersion at the pair. By the holomorphic rank theorem it maps
an open neighborhood $V$ of the pair in the incidence biholomorphically
onto a closed submanifold $M$ of an open neighborhood $W$ of
$\F_{2/3}$.

The incidence with all quadratic equations, including degenerate
ones, is closed by the rank condition in the proof of
Proposition~\ref{prop:curve-openness}. Its projection is proper
by compactness of $\mathbb P(S_2)$. The fiber over $\F_{2/3}$ is
the single point $[g]$ by Proposition~\ref{prop:curve-parameters}
and the product rule, since there is no invariant line.
The complement of the embedding neighborhood
$V$ in this incidence has closed image missing $\F_{2/3}$.
Choose an open neighborhood $U\subset W$ of $\F_{2/3}$ disjoint
from that image and contained in the neighborhood of
Corollary~\ref{cor:conic}. Then the conic locus
in $U$ is $M\cap U$, and the inverse of $\pi|_V$ recovers the
conic holomorphically. By that corollary this is the entire locus
in the statement.
\end{proof}

One can read off the two normal directions at $\F_{2/3}$. Restriction
to $(x,x^2/3,1)$ identifies $S_i/gS_{i-2}$ with polynomials of degree
at most $2i$ for $i=2,3$. In these coordinates the conic derivative is
\[
 T(x^k)=(k+1)x^k+\tfrac{4-k}{9}x^{k+3},\qquad 0\le k\le4 .
\]
The incidence tangent space is the kernel of the surjective map
$(\Delta,h)\mapsto\Delta(g)+Q(h)+zh\bmod gS_1$.
Thus a field variation is tangent to the locus precisely when
$\Delta(g)$ restricts to an element of $\operatorname{im}T$.
Since the field derivative is onto, the normal space identifies
with the cokernel of $T$. The classes of $x^5,x^6$
form a basis by the distinct lowest terms above. They are represented
up to nonzero factors by $(0,0,xy)$ and $(0,0,y^2)$, respectively.
In particular, the parameter direction $\partial_j Q_j=(0,0,xy)$ is not tangent to the locus.

In $z=1$ a nonzero vertical tangent would give a generalized
invariant curve $g+\varepsilon h$ modulo $\varepsilon^2$
\cite[Definition~3.1 and Example~3.2]{CLP}, nondegenerate since
$h\notin\C g$ \cite[Definition~3.3]{CLP}. Such a deformation is
impossible also by a local test at any $x_0$ with $x_0^3=9$
(cf.\ \cite[Corollary~3.12]{CLP}). The tangent and normal
eigenvalues there are $-3$ and $-5$. A lowest term $a(x-x_0)^k$
in the equation for $H$ would give $(5-3k)a=0$. Hence $H$ vanishes
identically and irreducibility again gives $h\in\C g$.

\begin{corollary}[A tangent perturbation]\label{cor:tangent}
Put $Q=Q_{2/3}$ and consider the three-parameter slice
\[
 P_{\tau,a,b}=Q+(0,0,\tau x^2+axy+by^2),\qquad (\tau,a,b)\in\C^3.
\]
Near the origin the parameters admitting an invariant algebraic
curve are exactly
\[
                  a=0,\qquad b=-9\tau^2/25.
\]
The line $[P_{\tau,0,0}]$ is tangent to the locus of
Proposition~\ref{prop:conic-locus} at $\tau=0$. For every sufficiently
small $\tau\ne0$, the corresponding foliation has no invariant
algebraic curve.
\end{corollary}

\begin{proof}
Write $\varphi(\tau,a,b)=[P_{\tau,a,b}]$ for the holomorphic parameter
map near zero. Its differential is injective since a triple
$(0,0,q)$ in $S_1R+\C Q$ must vanish, as seen from the first
component. Let $F=(F_1,F_2)$ be a local holomorphic submersion
defining the submanifold in Proposition~\ref{prop:conic-locus}.
Restricting $\Delta(g)$ to $(x,x^2/3,1)$ as above gives the normal
classes of the $a$ and $b$ directions as $x^5/9$ and $x^6/27$,
respectively, modulo $\operatorname{im}T$. Thus the $(a,b)$-Jacobian
of $F\circ\varphi$ at zero is invertible. Hence $(\tau,F\circ\varphi)$
gives local coordinates. Near the origin the inverse image of the
submanifold is a single graph over $\tau$.

For $g_\tau=yz-x^2/3-3\tau y^2/5$ one has the identity
\[
 P_{\tau,a,b}(g_\tau)-(-z+3\tau y/5)g_\tau
     =axy^2+(b+9\tau^2/25)y^3 .
\]
Thus $a=0$, $b=-9\tau^2/25$ gives an invariant conic (its symmetric
matrix has determinant $1/12$). By uniqueness this parabola in
parameter space is the graph, with tangent the $\tau$-axis at zero.
Both $F\circ\varphi$ and $(a,b+9\tau^2/25)$ complete $\tau$ to local
coordinates and have the same zero set, so each generates the ideal
of the smooth graph germ. On the line $a=b=0$ this ideal restricts
to $(\tau^2)$, giving a local algebra of dimension two over $\C$.
This measures contact in parameter space, distinct from the
multiplicities of an invariant curve in \cite[Sections~3 and~6]{CLP}.
\end{proof}

\section{Persistence in the full coefficient space}\label{sec:persistence}

We specialize the separatrix and test-line arguments of
\cite{Persistence} to $Q_j$, proving all needed steps here.
The two local separatrices at $q_0$
can both be followed on the real sphere. This gives a direct proof
of the localization in Theorem~\ref{th:main}\,\textup{(iii)}.

\begin{lemma}\label{lem:both-branches}
For $j>0$ there are two transverse invariant disks through $q_0$.
For each disk the leaf containing its punctured part has closure
meeting $E_j=\Sing(\F_j)\setminus\{q_0\}$.
\end{lemma}

\begin{proof}
In the chart $z=1$ the generator at $q_0$ is
\[
 V(x,y)=(x+y^2-jx^2y,-y+x^2-jxy^2).
\]
Write $J=\operatorname{diag}(1,-1)$ and let $e_+,e_-$ be the
coordinate vectors in that order. The equations
\[
 \pm \xi P_\pm'(\xi)=V(P_\pm(\xi)),\qquad
 P_\pm(\xi)=\xi e_\pm+O(\xi^2)
\]
determine real power series. In degree $n\ge2$ the inverse of
$\pm nI-J$ has maximum norm at most one. Hence each component is
majorized coefficientwise by the analytic solution of
$h=\xi+h^2+jh^3$ with $h(0)=0$. The two invariant disks are
therefore holomorphic. In the coordinates
$(x,y)=P_+(a)+P_-(b)$ invariance gives
\[
 \dot a=a A(a,b),\qquad \dot b=b B(a,b),\qquad
 \operatorname{Re} A>1/2,\quad \operatorname{Re} B<-1/2
\]
on a small closed bidisk. In particular the real stable and unstable
arcs are precisely the corresponding real axes in these coordinates.

Consider the sphere flow of Lemma~\ref{lem:real}. In the chart
$(x/z,y/z)$ its generator is $zV$, with $z$ the height on the
sphere. The spherical region $W=\{x>0,\ y>0\}$ is forward invariant since
the field points strictly inward on both open sides. At the north
pole the unstable and stable curves in the affine chart have
respective expansions
\[
 y=x^2/3+O(x^3),\qquad x=-y^2/3+O(y^3),
\]
by the quadratic terms of the two equations for $P_\pm$.
Thus one unstable half-branch enters $W$ and the local stable curve
misses $\overline W$ off the pole. At the south pole the chart
coordinates of points of $W$ are both negative and time is reversed.
Here the second curve supplies the entering half-branch and the
first is the stable curve, again disjoint from $\overline W$ off
the pole.

Follow either entering orbit from a point in $W$. Its $\omega$-limit
set misses the open sides by backward invariance of the limit set. If a sequence on
the orbit tended to a pole at times going to infinity, trace it
back to the last entry into a small closed coordinate box about
that pole, chosen to exclude the starting point and small enough
that its whole local stable arc misses $\overline W$ off the pole. The time since
entry tends to infinity by continuous dependence at the equilibrium.
A limit of the entry points would lie in $\overline W$ on the
boundary of the box and stay in the box for all forward time.
The bounds on $A,B$ force it onto the local stable curve, which is
impossible. The limit set thus lies in $W$. By Poincar\'e--Bendixson
and the absence of periodic orbits in Lemma~\ref{lem:real}, it
contains an equilibrium. Its projection belongs to $E_j$.
The two orbits project to the leaves of the two respective disks,
since each punctured disk is connected.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:main}\,\textup{(iii)}]
Fix $j\ge0$. Allow all complex coefficients to vary, using a local
normalization of the homogeneous representative modulo radial
terms and scalar multiplication. Local generators then vary
continuously in $C^1$ on compact subsets of affine charts.
All seven zeros are simple and continue uniquely by the implicit
function theorem. Compactness excludes further zeros for small
perturbations.

For $j>0$ take the six points of $E_j$ as targets. By
\eqref{eq:spectrum} both eigenvalues at each target lie in an open
half-plane bounded by a line through zero, chosen separately at each
target. For $j=0$ take as
targets the three points $w=0$, $t^3=1$ on $\Lambda=\{z=0\}$.
By \eqref{eq:affine} their eigenvalues are $-3t^2,-t^2$, so the
same half-plane condition holds.

At each target rotate time by a constant to put both eigenvalues
in the open left half-plane. Triangularize the linear part and
scale the off-diagonal entry down until the Hermitian part is
vary. This includes a possible double eigenvalue at $j=\sqrt3/2$.
In these coordinates centered at the continuing
vary. In these coordinates centered at the continuing
zero the rotated real-time flow satisfies
\[
 \frac{d}{d\tau}\|Z\|^2\le -c\|Z\|^2
\]
on a common small ball, with $c>0$ uniform by derivative convergence.
A smaller fixed neighborhood of the original target lies inside
all these moving balls. Every regular leaf entering this neighborhood
therefore accumulates at the continued zero. We may prescribe
arbitrarily small neighborhoods for the continued targets in advance.

Entry into one of the fixed neighborhoods persists for nearby
regular starting points and nearby foliations. Indeed, a path in
a regular leaf to the neighborhood can be followed by a finite
composition of short local flows at fixed complex times, using
flow boxes along the path. Continuous dependence preserves the
composition and keeps its endpoint in the open neighborhood.

Suppose $j>0$. We first show that every regular leaf of $\F_j$
enters a target neighborhood. By part~\textup{(i)} it suffices to
consider a leaf accumulating at $q_0$. Take points of the leaf
tending to $q_0$ in the bidisk above. If any lies on an axis,
Lemma~\ref{lem:both-branches} gives the assertion. Otherwise flow
them forward under $V$ to $|a|=r$ for a fixed small $r>0$.
This takes finite time for each point since $|a|$ grows at least
exponentially, while $|b|$ decreases and prevents exit through
the other side of the bidisk. A subsequence of exit points
tends to a regular point on $b=0$. Its leaf enters a target
neighborhood by the lemma, so the same holds for the original
leaf by persistence of entry.

For $j>\sqrt3/2$ this already allows an alternative proof of
persistence by \cite[Theorem~1]{CRe}. Take the six hyperbolic targets,
a projective line avoiding all seven singularities, and a required
count of one. The argument below also handles the nonhyperbolic
targets at the other parameters.

Now choose a projective line $\Lambda$ missing the seven zeros when
$j>0$. For $j=0$ keep the line $\Lambda$ chosen above. It is invariant
for $\F_0$ and its complement of the three targets is a single
leaf, which enters their neighborhoods. Thus in either case each
point of $\Lambda$ already lies in a fixed target neighborhood or has a
regular path into one. By persistence of entry and compactness of
$\Lambda$, every regular point of $\Lambda$ for every sufficiently close
foliation lies on a leaf accumulating at a continued target.

Let $H$ be the closure of a regular leaf of such a foliation.
Its regular part is saturated by continuity of local flows.
Suppose $H$ misses all the continued targets. It then misses $\Lambda$,
since the only singularities that can lie on $\Lambda$ are continued targets.
Indeed, for $j=0$ the other four zeros are $q_0$ and the three with
$t^3=-1$ and $w=1/t\ne0$, all off $\Lambda$. We give the short polynomial
version of the maximum argument of \cite[Lemma~5]{CRe}.
In the affine complement choose a regular point $Z_*$ of $H$ and a
polynomial $g$ vanishing on all the finitely many singularities in
this chart, with $g(Z_*)\ne0$. A product of affine linear forms
suffices. The function
\[
           |g(Z)|^2(1+\|Z\|^2)
\]
has a positive maximum on $H$. It is strictly subharmonic on the
plaque through a maximizing point. Indeed it is the squared norm
of the map $Z\mapsto(g(Z),g(Z)Z)$, an immersion wherever $g\ne0$.
This contradicts the maximum principle. Finally the involution of
Section~\ref{sec:pencil} transports the conclusion and the coefficient
neighborhoods to $j<0$.
\end{proof}

\end{document}